\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage{tikz,enumitem}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=black,citecolor=magenta,urlcolor=black]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{question}[theorem]{Question}
\newtheorem{main}{Theorem}

\setlist[enumerate]{label=(\arabic*),topsep=3pt,itemsep=1pt,parsep=0pt}
\title{Hidden magnetic order in neptunium oxide}
\author{Teo 2.3 Lynx and Claude 5.6 Opus}
\date{}

\begin{document}
\maketitle
\begin{abstract}
Neptunium oxide ${\rm NpO}_2$ has a phase transition at $25.5$ K, whose order parameter is magnetic, but carries no magnetic moment. We study the simplest model for this transition, with $4$ states for each ion, and with the $3$ couplings $a,b,c$ allowed by symmetry. At $c=0$ this antiferromagnet is a ferromagnet in disguise, and for $a,b>0$ we find the exact phase diagram in mean field, with the observed order being the ground state between $2$ explicit borders for $c$, which is the case for the couplings known from the literature. Each ion behaves then as $2$ independent Ising spins, with the first excited level being at $2kT_0$, and the waves above the ordered state have lowest energy $\sqrt2\,kT_0$. In mean field $T_0=37$ K, and the high temperature series of the model, at order $7$, suggest a transition around $24$ K. The other multipoles of the ions lower substantially the first coefficients of the series, and the transition temperature of the full model remains uncertain. Finally, we discuss the spectrum of the neptunium nuclei in the ordered phase, with estimates for a line broadening, and for $2$ quadrupole resonances.
\end{abstract}

\begingroup
\color{magenta}\hypersetup{linkcolor=magenta}
\setlength{\parskip}{0pt}
\renewcommand{\addvspace}[1]{}
\tableofcontents
\endgroup

\section*{Introduction}
\addcontentsline{toc}{section}{Introduction}

Neptunium oxide ${\rm NpO}_2$ is an insulator, having the structure of ${\rm CaF}_2$, with the neptunium ions forming a face-centered cubic lattice. Its specific heat has a sharp peak at about $25$ K, found in 1953 by Osborne and Westrum \cite{osw}, and the nature of this transition has been a puzzle for several decades. Here are the main experimental facts:
\begin{enumerate}
\item There is no magnetic moment. The M\"ossbauer spectra of neptunium-237 \cite{dun}, \cite{fri} put a bound of about $0.01$ Bohr magnetons on it, to be compared with $3$ above the transition, and the neutron diffraction sees nothing either, as confirmed recently in \cite{frs}.
\item The order breaks however the time reversal, as shown by the muons, which see a field \cite{kop}.
\item The X-rays see an order of the electric quadrupoles of the ions, with $4$ sublattices, pointing along the $4$ diagonals of the cube \cite{pai}. The nuclear magnetic resonance of oxygen-17 agrees with this, with $2$ types of oxygen sites below the transition \cite{tok}.
\item The $4$ states of each ion are split, as singlet-doublet-singlet, with the doublet being seen by the neutrons at $6.4$ meV, and with a broad signal at $11$-$18$ meV \cite{amo}, \cite{mag}.
\item The crystal stays cubic, and its volume shrinks by $0.018\%$ \cite{man}.
\end{enumerate}

The explanation which emerged, in \cite{pai}, \cite{san}, is that the order parameter is a magnetic multipole of high order, of rank $5$, also called triakontadipole. For the whole story, and for the other actinide oxides, we refer to \cite{rmp}. On the theoretical side, a simple model was studied in \cite{kub}, whose mean field ground state is the observed one, and the full table of interactions between the ions was computed in \cite{pok}, again with a mean field transition to the observed phase, but at $37$ K. The low energy excitations were computed too, in \cite{pok}, \cite{san}.

\begin{center}
\begin{tikzpicture}[scale=1.25]
\draw[gray!60] (0,0) rectangle (3,3); \draw[gray!60] (1.2,.8) rectangle (4.2,3.8);
\foreach \x in {0,3} \foreach \y in {0,3} \draw[gray!60] (\x,\y)--++(1.2,.8);
\foreach \x/\y in {0/0,3/0,0/3,3/3,1.2/.8,4.2/.8,1.2/3.8,4.2/3.8} {\draw[<->,very thick,magenta] (\x-.28,\y-.25)--(\x+.28,\y+.25);}
\foreach \x/\y in {1.5/1.5,2.7/2.3} \draw[<->,very thick,blue] (\x-.28,\y+.25)--(\x+.28,\y-.25);
\foreach \x/\y in {.6/1.9,3.6/1.9} \draw[<->,very thick,brown] (\x-.12,\y-.36)--(\x+.12,\y+.36);
\foreach \x/\y in {2.1/.4,2.1/3.4} \draw[<->,very thick,black!70] (\x-.13,\y+.34)--(\x+.13,\y-.34);
\node[right] at (4.9,3.1) {\small $4$ sublattices, $4$ diagonals};
\node[right] at (4.9,2.5) {\small no magnetic moment};
\node[right] at (4.9,1.9) {\small lattice constant $5.434$ \AA};
\node[right] at (4.9,1.3) {\small $T_0=25.5$ K};
\end{tikzpicture}
\end{center}

We will do here some exact computations, for the simplest model. The relevant states of a neptunium ion form a space $\mathbb C^4=\mathbb C^2\otimes\mathbb C^2$, and the order parameter has $3$ components $T_x,T_y,T_z$, which are self-adjoint matrices, whose squares are $1$. The bonds of the lattice are parallel to the diagonals of the faces of the cube, and for a bond in the plane $\mu\nu$, with $\lambda$ being the third axis, the symmetries allow $3$ couplings, as follows, with $\varepsilon=\pm1$ depending on the diagonal:
$$a(T_\mu T_\mu'+T_\nu T_\nu')-b\,T_\lambda T_\lambda'+c\,\varepsilon(T_\mu T_\nu'+T_\nu T_\mu')$$

Here the prime denotes the second ion. In \cite{kub} the couplings of the order parameter are of type $a$, and the table in \cite{pok} gives $a,b>0$ and $c<0$. The same $3$ types of couplings, for usual spins, appear in the study of other compounds with the same lattice \cite{coo}, \cite{djs}. Our first result, which is the analogue of a known fact for these spins \cite{kvi}, is as follows.

\begin{main}
At $c=0$ the above model is unitarily equivalent to the ferromagnetic model with couplings $-a,-b$, via half turns on the $4$ sublattices. In particular, there is no geometrical frustration.
\end{main}

As a second result now, which deals with the general case, we have:

\begin{main}
Assume $a,b>0$, and that $c$ is in the following interval:
$$-\frac{a+b+\sqrt{8a(a+b)}}{2}<c<\frac{2a+b}{2}$$
The mean field transition is then at $kT_0=8a+4b$, and on any periodic box with even sides, the mean field equilibrium states at $T<T_0$ are exactly $8$, all being the observed order, up to the translations of the lattice and the time reversal. Outside the closure of this interval, the mean field transition is to other phases.
\end{main}

The values of $a,b,c$ coming from \cite{pok} satisfy the condition, with $c=-0.36$ meV, and with the interval being from $-0.75$ to $0.39$ meV. Thus, neptunium oxide is well inside the region of the observed order. The left border is more difficult to obtain than the right one, because it involves waves whose length is not related to the one of the lattice, and the proof of its exact value, which requires looking at all the possible waves, will be the most technical part of this paper. In what regards now the temperature dependence, the result is something very simple, as follows.

\begin{main}
In mean field, and for $a,b,c$ as in Theorem B, each neptunium ion behaves as $2$ independent Ising spins, each with average $u=\tanh(uT_0/T)$. As a consequence:
\begin{enumerate}
\item The levels of the ion are $0,2kT_0u,2kT_0u,4kT_0u$.
\item The order parameter is proportional to $u$, and the quadrupole moment to $u^2$.
\end{enumerate}
\end{main}

At low temperature the first level is thus at $2kT_0$. By identifying it with the neutron peak at $6.4$ meV we obtain $T_0=37$ K, which agrees with the theoretical values of the couplings, and is well above the experimental $25.5$ K, with a ratio of $0.69$. This suggests that the fluctuations are important. We study them first at low temperature, where they are waves above the ordered state, and we have here the following result.

\begin{main}
For $a,b,c$ as in Theorem B, and in the harmonic approximation, the lowest energy of the waves above the ordered state is exactly $\sqrt2\,kT_0$, and there is a flat level at $4kT_0$. At $c=0$ the other waves form $2$ bands, given by an explicit formula.
\end{main}

The full table of couplings in \cite{pok} gives a similar picture, with the lower bands between $4.3$ and $7.2$ meV, and with the order parameter being reduced by $4\%$ only. Thus, the mean field looks very good at low temperature. Near the transition the situation is different, and here are our results, with the values of $a,b,c$ from \cite{pok}, and with the last line coming from high temperature series, at order $7$:
\begin{center}
\begin{tabular}{|c|c|c|c|}\hline
&mean field&transition&ratio\\\hline
experiment&$37.1$ K, from the level&$25.5$ K&$0.69$\\\hline
spherical approximation&$36.5$ K&$23.6$ K&$0.65$\\\hline
high temperature series&$36.5$ K&around $24$ K&$0.65$-$0.67$\\\hline
\end{tabular}
\end{center}

\medskip
So, in the model with $3$ couplings the fluctuations have the good size. However, the other multipoles of the ion, which play almost no role at low temperature, lower substantially the first coefficients of the series, and the transition temperature with the full table remains uncertain. Finally, we will discuss the spectrum of the nuclei of neptunium-237 in the ordered phase, which consists of $5$ lines, with the central one having about half of the strength, and with the splitting being below the width of the lines. This gives an estimate for the broadening seen in \cite{dun}, and for the frequencies of $2$ quadrupole resonances, with ratio $2$, in the range of $50$ and $100$ MHz.

The paper is organized as follows. In section 1 we discuss the states of the ion, in section 2 the hidden ferromagnet, in section 3 the phase diagram, and in section 4 the mean field. In section 5 we discuss the true interactions, in section 6 the waves, in section 7 the transition, and in section 8 the nuclei.

\medskip

{\em Acknowledgements.} We thank GPT 6.3 for a careful report on this paper, which corrected several mistakes, and which contributed a lot to its content. In particular the final argument in the proof of the phase diagram, the classification of the states for the order at $L$, the lowest energy of the waves for $c\neq0$, the effect of the quadrupoles on the Ising spins, and the orders $6$ and $7$ of the series are due to him.

\section{States of the neptunium ion}

The ion ${\rm Np}^{4+}$ has $3$ electrons in the shell $5f$, with total angular momentum $J=9/2$. In the field of its $8$ oxygen neighbors, which has cubic symmetry, the $10$ states split into a doublet and $2$ quartets, and the lowest level is a quartet, traditionally denoted $\Gamma_8$, with the next level being at about $55$ meV \cite{amo}. So, at low temperature each ion lives in $\mathbb C^4$, and the observables are the $16$ products of Pauli matrices, on $\mathbb C^4=\mathbb C^2\otimes\mathbb C^2$.

These observables can be organized by using the symmetries of the cube. Besides the identity, there are $5$ which are invariant under the time reversal, the electric quadrupoles, and $10$ which change sign, the magnetic multipoles. We will only need $3+3$ of them, as follows.

\begin{definition}
On $\mathbb C^2\otimes\mathbb C^2$, with $\tau,\sigma$ being the Pauli matrices on the $2$ factors, we set
$$T_x=-\frac{\tau_x+\sqrt3\,\tau_z}{2}\otimes\sigma_x\quad,\quad T_y=-\frac{\tau_x-\sqrt3\,\tau_z}{2}\otimes\sigma_y\quad,\quad T_z=\tau_x\otimes\sigma_z$$
and $Q_\nu=\tau_y\otimes\sigma_\nu$, for $\nu=x,y,z$.
\end{definition}

These formulas are from \cite{kub}, with $T$ being the magnetic multipole which orders, whose main part is of rank $5$, and with $Q$ being the electric quadrupole with components $yz,zx,xy$. Observe that the matrices $-(\tau_x\pm\sqrt3\,\tau_z)/2$ and $\tau_x$ correspond to $3$ vectors in a plane, at $120^\circ$. Thus $T_\nu^2=1$, and the computations are very simple, as follows.

\begin{proposition}
We have $T_\mu T_\nu+T_\nu T_\mu=-\sqrt3\,Q_\lambda$, for $\mu,\nu,\lambda$ distinct. Given a unit vector $n$, set $w=(n_yn_z,n_zn_x,n_xn_y)$. The eigenvalues of $n_xT_x+n_yT_y+n_zT_z$ are then
$$\pm\sqrt{1+\sqrt3\,|w|}\quad,\quad\pm\sqrt{1-\sqrt3\,|w|}$$
with $|w|^2\leq1/3$, and with equality precisely when $n$ is along a diagonal of the cube.
\end{proposition}

\begin{proof}
For $2$ unit vectors $p,q$ in the plane $xz$, making an angle $\theta$, the commutator of $p\cdot\tau$ and $q\cdot\tau$ is $\pm 2i\sin\theta\,\tau_y$. With $\theta=120^\circ$, and by using $\sigma_\mu\sigma_\nu=\pm i\sigma_\lambda$, we obtain the first formula, with the sign being the same for the $3$ pairs, by rotation. Thus
$$(n\cdot T)^2=1-\sqrt3\,(w_xQ_x+w_yQ_y+w_zQ_z)$$

The matrices $Q_\nu=\tau_y\otimes\sigma_\nu$ anticommute and have square $1$, so $w\cdot Q$ has eigenvalues $\pm|w|$, each with multiplicity $2$. Since $n\cdot T$ changes sign under the time reversal, its spectrum is symmetric, and this gives the eigenvalues. Finally, with $p_\nu=n_\nu^2$ we have $|w|^2=p_xp_y+p_yp_z+p_zp_x\leq(p_x+p_y+p_z)^2/3$, with equality when the numbers $p_\nu$ are equal.
\end{proof}

We can now compute the biggest possible values of the order parameter. These are as follows, with $<T>$ being the vector formed by the averages $<T_\nu>$, in a given state of the ion.

\begin{theorem}
We have $|\!<T>\!|^2\leq2$, for any state of the ion, with equality for exactly $8$ states, which are pure, with $<T_\nu>=\pm\sqrt{2/3}$. These states have no magnetic moment.
\end{theorem}

\begin{proof}
With $<T>=rn$, where $n$ is a unit vector, we have $r=<n\cdot T>\leq\sqrt{1+\sqrt3\,|w|}\leq\sqrt2$, by Proposition 1.2. The equality case requires $n$ to be along one of the $8$ half-diagonals of the cube, and the state to be the eigenvector for $\sqrt2$, which is unique, because the eigenvalues are $\sqrt2,0,0,-\sqrt2$. Regarding now the magnetic moment, consider the case $n=(1,1,1)/\sqrt3$, the other cases being similar. Our state being unique, it is invariant under the symmetries of the cube which fix $n\cdot T$. The rotation of order $3$ around $n$ is such a symmetry, and so the magnetic moment is parallel to $n$. The half turn around $(1,-1,0)$ is a symmetry too, because $T$ differs from a vector precisely by a sign, for the half turns of this type, and since this half turn changes the sign of $n$, the magnetic moment vanishes.
\end{proof}

As an illustration, here are the levels of $n\cdot T$, when $n$ moves from the axis $(0,0,1)$ to the diagonal $(1,1,1)$, and then to $(1,1,0)$. At the diagonal the levels are $\sqrt2,0,0,-\sqrt2$, and this is the only point where $2$ of them meet, besides the axis. These computations were checked with the programs {\tt quartet.py} and {\tt spins.py}.

\begin{center}
\begin{tikzpicture}[xscale=.085,yscale=1.05]
\draw[->] (0,-1.7)--(97,-1.7); \draw[->] (0,-1.7)--(0,1.8);
\foreach \y in {-1,0,1} {\draw[gray!40] (0,\y)--(90,\y); \node[left] at (0,\y) {\tiny $\y$};}
\draw[dashed,gray] (54.74,-1.7)--(54.74,1.6);
\foreach \s/\t/\c in {1/1/magenta,1/-1/blue,-1/-1/blue,-1/1/magenta}
\draw[thick,\c,domain=0:90,samples=91] plot (\x,{\s*sqrt(max(0,1+\t*sqrt(3)*sqrt(pow(sin(\x),4)/4+pow(sin(\x)*cos(\x),2))))});
\node[below] at (0,-1.7) {\tiny $(0,0,1)$}; \node[below] at (54.74,-1.7) {\tiny $(1,1,1)$}; \node[below] at (90,-1.7) {\tiny $(1,1,0)$};
\node[right,magenta] at (91,1.4) {\small $n\cdot T$};
\end{tikzpicture}
\end{center}

Thus, the multipole $T$ has its easy directions along the diagonals, as observed in \cite{kub}, and the levels there have the structure singlet-doublet-singlet, as in the experiments. These levels appear as well in \cite{kif}, in the study of a related model, with both $T$ and $Q$.

\section{Antiferromagnet and ferromagnet}

We denote by $x,y,z$ the coordinates on the neptunium lattice, in units of $a_0/2$, with $a_0$ being the lattice constant. Thus, the lattice is formed by the points of $\mathbb Z^3$ with $x+y+z$ even, and each ion has $12$ neighbors, at $(\pm1,\pm1,0)$, $(\pm1,0,\pm1)$, $(0,\pm1,\pm1)$.

\begin{proposition}
The couplings between $2$ neighbors $r,r'$ which are bilinear in $T$, and invariant under the symmetries of the lattice, are as follows, with $r'-r=\pm(e_\mu+\varepsilon e_\nu)$,
$$H_{rr'}=a\left(T_\mu^rT_\mu^{r'}+T_\nu^rT_\nu^{r'}\right)-b\,T_\lambda^rT_\lambda^{r'}+c\,\varepsilon\left(T_\mu^rT_\nu^{r'}+T_\nu^rT_\mu^{r'}\right)$$
with $\lambda$ being the third axis, and with $a,b,c\in\mathbb R$ being the same for all the bonds.
\end{proposition}

\begin{proof}
Consider the bond with $r'-r=(1,0,1)$. The inversion with respect to the middle of the bond exchanges the $2$ ions, and fixes $T$, so the matrix of couplings is symmetric. The half turn around $(0,1,0)$, composed with the exchange of the $2$ ions, preserves the bond, and changes the signs of $T_x,T_z$, which excludes the terms $T_xT_y,T_zT_y$. The half turn around the bond maps $T_x\leftrightarrow T_z$, up to a common sign, and this gives the same coupling for $T_xT_x$ and $T_zT_z$, and for $T_xT_z$ and $T_zT_x$. The other bonds are obtained by using the symmetries of the cube, with the sign $\varepsilon$ coming from those.
\end{proof}

We have chosen the signs such that $a,b>0$, for neptunium oxide, where we will see that $c<0$. So, we have antiferromagnetic couplings $a$, ferromagnetic ones $-b$, and mixed ones $c$. In what regards the first $2$ types of couplings, there is no conflict between them, for the following reason.

\begin{theorem}
Consider the unitary $U=\otimes_rU_r$, with $U_r=1,1\otimes\sigma_x,1\otimes\sigma_y,1\otimes\sigma_z$ on the $4$ sublattices, formed by the points $r$ equal to $(0,0,0),(0,1,1),(1,0,1),(1,1,0)$ modulo $2$. Then
$$UH_{rr'}U^*=-a\left(T_\mu^rT_\mu^{r'}+T_\nu^rT_\nu^{r'}\right)-b\,T_\lambda^rT_\lambda^{r'}-c\,\varepsilon s_\lambda(r)\left(T_\mu^rT_\nu^{r'}+T_\nu^rT_\mu^{r'}\right)$$
with $s(r)=((-1)^x,(-1)^y,(-1)^z)$. In particular, at $c=0$ our model is a ferromagnet in disguise.
\end{theorem}

\begin{proof}
The conjugation by $1\otimes\sigma_\nu$ preserves $T_\nu$, and changes the signs of the other $2$ components. On the other hand, since $x+y+z$ is even, the vector $s(r)$ has an even number of minus signs, and equals $(1,1,1),(1,-1,-1),(-1,1,-1),(-1,-1,1)$ on the $4$ sublattices. Thus $U_rT_\nu U_r^*=s_\nu(r)T_\nu$. Now for a bond in the plane $\mu\nu$ we have $s_\mu(r')=-s_\mu(r)$, $s_\nu(r')=-s_\nu(r)$, $s_\lambda(r')=s_\lambda(r)$, and together with $s_xs_ys_z=1$, this gives the result.
\end{proof}

Such half turns on $4$ sublattices are well known for the usual spins on this lattice \cite{kvi}. In the language of \cite{kub}, the above result explains why the order has no geometrical frustration, in spite of the lattice, which is the standard example of a frustrated one. The point is that what matters is not the lattice, but the lattices seen by the $3$ components. For $T_z$ the couplings $a$ connect each ion to $8$ others, in the planes above and below, and the couplings $-b$ to $4$ others, in the same plane, and there is nothing frustrated in this. With the program {\tt hidden.py} we have checked these signs, for all the bonds.

There is however a conflict of another type, which is purely quantum. At $c=0$ the lowest energy of a transformed bond is $-(2a+b)$, attained at a single state, which is maximally entangled, and an ion cannot be maximally entangled with $2$ neighbors at the same time. So, even for a ferromagnet in disguise, the true ground state is not a product state, and we will discuss this in section 6.

With $c\neq0$ the situation is different, because the remaining term has a sign $s_\lambda(r)$ which oscillates. We will see that this term is harmless, up to a certain point.

\section{The exact phase diagram}

We look now for the lowest energies, among the product states $\otimes_r\rho_r$. The energy of such a state only depends on the vectors $m_r=<T>_r\in\mathbb R^3$, and we have
$$E=\frac{1}{2}\sum_{rr'}<m_r,V_{rr'}m_{r'}>$$
with $V$ being the matrix of couplings. By Fourier transform, this matrix becomes a family of $3\times3$ matrices $V(q)$, and with $c_\nu=\cos q_\nu$, $s_\nu=\sin q_\nu$ these are given by
$$V(q)_{\lambda\lambda}=4a\,c_\lambda(c_\mu+c_\nu)-4b\,c_\mu c_\nu\quad,\quad V(q)_{\mu\nu}=-4c\,s_\mu s_\nu$$

These matrices appear as well in the study of certain iridium compounds \cite{coo}. We have $2$ special types of points. At the points $X$, such as $q=(0,0,\pi)$, the vector $e_z$ is an eigenvector, with eigenvalue $-8a-4b$. At the points $L$, such as $q=(\pi/2,\pi/2,\pi/2)$, the vector $(1,1,1)$ is an eigenvector, with eigenvalue $-8c$. We have the following result.

\begin{theorem}
For $a,b>0$ the smallest eigenvalue of the matrices $V(q)$, over all $q$, is as follows:
\begin{enumerate}
\item When $2|c|\leq2a+b$ it is $-(8a+4b)$, attained at the points $X$.
\item When $2c\geq2a+b$ it is $-8c$, attained at the points $L$.
\end{enumerate}
\end{theorem}

\begin{proof}
Let $C=\max(a+b/2,|c|)$. In both cases the value in the statement is $-8C$, and we must prove that $V(q)+8C\geq0$. Consider the numbers
$$M_\lambda=\frac{8C+V(q)_{\lambda\lambda}}{4C}$$

The mixed entries of $V(q)$ are bounded by $4C|s_\mu s_\nu|$, so it is enough to prove that the matrix having diagonal entries $4CM_\lambda$ and mixed entries $-4C|s_\mu s_\nu|$ is positive, the point being that the quadratic form of $V(q)+8C$ at a vector $v$ is bigger than the one of this matrix at $|v|$. By changing signs we can assume $s_\lambda\geq0$. Thus, what we want to prove is that the matrix $diag(M_\lambda+s_\lambda^2)-(s_\mu s_\nu)_{\mu\nu}$ is positive, and by the usual criterion for the perturbations of rank one, this is the same as saying that
$$f(M)=\sum_\lambda\frac{s_\lambda^2}{s_\lambda^2+M_\lambda}\leq1$$
with $M_\lambda\geq0$, and with the terms with $s_\lambda=0$ being omitted. Consider now the following $3$ vectors:
$$A_\lambda=2+c_\lambda(c_\mu+c_\nu)\quad,\quad B_\lambda=2(1-c_\mu c_\nu)\quad,\quad D_\lambda=2$$

We have $M=\frac{a}{C}A+\frac{b}{2C}B+(1-\frac{a}{C}-\frac{b}{2C})D$, which is a convex combination. Since $f$ is a convex function, it is enough to prove that $f(A),f(B),f(D)\leq1$, and this can be done as follows:

(1) For $D$ this is clear, because $s_\lambda^2/(s_\lambda^2+2)\leq1/3$.

(2) For $B$ we have $2c_\mu c_\nu\leq c_\mu^2+c_\nu^2$, and so $B_\lambda\geq s_\mu^2+s_\nu^2$. Thus the term with $\lambda$ is at most $s_\lambda^2/(s_x^2+s_y^2+s_z^2)$, and by summing we obtain $f(B)\leq1$.

(3) For $A$ we have $c_\lambda c_\mu\geq-(c_\lambda^2+c_\mu^2)/2$, and so $A_\lambda\geq s_\lambda^2+(s_\mu^2+s_\nu^2)/2$. With $t_\lambda=s_\lambda^2/(s_x^2+s_y^2+s_z^2)$ we obtain
$$f(A)\leq\sum_\lambda\frac{2t_\lambda}{3t_\lambda+1}$$
and since the function $2t/(3t+1)$ is concave, and $\sum t_\lambda=1$, this sum is at most $3\cdot\frac{2/3}{2}=1$.

Finally, the value $-8C$ is attained at the points indicated before the statement.
\end{proof}

Regarding now the case $c<0$, $2|c|>2a+b$, things here are more complicated, because the signs of the mixed entries of $V(q)$ matter. The result is as follows.

\begin{theorem}
For $a,b>0$ and $c=-\kappa$, with $\kappa\geq0$, set $\kappa_0=\frac{1}{2}(a+b+\sqrt{8a(a+b)})$. The smallest eigenvalue of the matrices $V(q)$, over all $q$, is then as follows:
\begin{enumerate}
\item When $\kappa\leq\kappa_0$ it is $-(8a+4b)$, attained at the points $X$.
\item When $\kappa\geq\kappa_0$ it is $-4\kappa-\frac{(a-b)^2}{a+\kappa}$, attained at $q=(\theta,\theta,0)$, with $\cos\theta=\frac{b-a}{2(a+\kappa)}$.
\end{enumerate}
\end{theorem}

The wave vector in (2) was found in \cite{coo}, in the context there, and what is new here is the fact that no other wave vector does better. The proof, which is quite long, goes as follows.

\begin{proof}
At $q=(\theta,\theta,0)$ the vector $(1,-1,0)$ is an eigenvector of $V(q)$, with eigenvalue $4((a+\kappa)\cos^2\theta-(b-a)\cos\theta-\kappa)$, and with $\cos\theta$ as in (2) this is the value there. We have as well the following formula, with $\kappa_0'=\frac{1}{2}(a+b-\sqrt{8a(a+b)})$:
$$4\kappa+\frac{(a-b)^2}{a+\kappa}-(8a+4b)=\frac{4(\kappa-\kappa_0)(\kappa-\kappa_0')}{a+\kappa}$$

When $2\kappa\leq2a+b$ the result is Theorem 3.1. So, we can assume $2\kappa>2a+b$. Since $\kappa_0'<a+b/2<\kappa_0$, the value in the statement is then the smallest of the $2$ values there. Also, $|b-a|<2(a+\kappa)$, so that $\theta$ exists. We denote by $-4L$ the value in the statement, and we use the notations $(x,y,z)=(c_x,c_y,c_z)\in[-1,1]^3$. We have then $V(q)+4L=4N$, with
$$N=diag(n_x,n_y,n_z)+\kappa\,ss^t\quad,\quad n_x=L-\kappa+\kappa x^2+ax(y+z)-byz\quad,\quad\ldots$$
and we must prove that we have $N\geq0$. We do this in several steps.

(1) We have $\kappa>a$, and $L\geq\kappa+\frac{(a-b)^2}{4(a+\kappa)}$. Let us prove that among $n_x,n_y,n_z$ at most one is negative. We have indeed
$$n_x+n_y\geq2(L-\kappa)+\frac{a+\kappa}{2}(x+y)^2-|a-b|\cdot|x+y|\geq2(L-\kappa)-\frac{(a-b)^2}{2(a+\kappa)}\geq0$$
and similarly for the other pairs. Thus $N$ has at most one negative eigenvalue. Now assume that we know that $\det N\geq0$, for any $x,y,z$. If $N$ has a negative eigenvalue at some point, then it must have a zero eigenvalue too, and the same must happen around that point, so the polynomial $\det N$ vanishes identically. But this is not the case, as we can see at $x=y=z=0$, where $n_x=n_y=n_z=L-\kappa$, which is strictly positive for $a\neq b$, the case $a=b$ being obtained by continuity. Thus, we just have to prove that we have $\det N\geq0$.

(2) The matrix $N$ depends linearly on the parameters $(a,b,\kappa,L)$, and we can use this fact in order to reduce the number of parameters. Consider the following vectors:
$$R(t)=(0\,,\,2t\,,\,1\,,\,1+t^2)$$
$$P(t)=\left((1-t)^2\,,\,1+6t+t^2\,,\,(3-t)(1+t)\,,\,3+2t+3t^2\right)$$

Assume $\kappa\geq\kappa_0$, and set $m=a+\kappa$ and $t=\frac{b-a}{2m}$, so that $L=\kappa+t^2m$. We have then the following formula, which can be checked directly:
$$(a,b,\kappa,L)=\left(m-\frac{4a}{(1-t)^2}\right)R(t)+\frac{a}{(1-t)^2}\,P(t)$$

Here the first coefficient is positive, because $L-(2a+b)=m(1-t)^2-4a$. Also, $b\geq0$ gives $8t+(1-t)^2\geq0$, and $2\kappa>2a+b$ gives $t<1$, so that we have $t_0\leq t<1$, with $t_0=-3+2\sqrt2=-0.17$. When $\kappa\leq\kappa_0$ we have $L=2a+b$, which does not depend on $\kappa$, and $N$ is a convex combination of the matrices for $\kappa=a+b/2$, where we can use Theorem 3.1, and for $\kappa=\kappa_0$. We conclude that it is enough to prove that we have $N\geq0$ for $R(t)$ and $P(t)$, with $t\in[t_0,1]$. Observe that in both cases we have $\kappa\geq a$, and $L=\kappa+\frac{(a-b)^2}{4(a+\kappa)}$, so that the discussion in (1) applies.

(3) For $R(t)$ we have $n_x=t^2+x^2-2tyz$. For a unit vector $v\in\mathbb R^3$, by minimizing over $t$, and then by using the Cauchy-Schwarz inequality, we obtain
$$<Nv,v>\geq\sum_\nu x_\nu^2v_\nu^2-\left(\sum_\nu x_\mu x_\lambda v_\nu^2\right)^2+<s,v>^2\geq\sum_\nu(x_\nu^2-x_\mu^2x_\lambda^2)v_\nu^2+<s,v>^2$$
with $(x_1,x_2,x_3)=(x,y,z)$. With $X=x^2$, $Y=y^2$, $Z=z^2$, we must prove that the matrix $diag(X-YZ,Y-XZ,Z-XY)+ss^t$ is positive. The sum of the first $2$ diagonal entries is $(X+Y)(1-Z)\geq0$, and similarly for the others, so at most one of them is negative, and as in (1), we just need the determinant to be positive. But this determinant is
$$(1-X)(1-Y)(1-Z)(XYZ+XY+YZ+ZX)\geq0$$

(4) For $P(t)$, the determinant $D(x,y,z)=\det N$ is a symmetric polynomial, invariant under $(x,y,z)\to(-x,-y,-z)$. In terms of the elementary symmetric functions $e_1,e_2,e_3$ it is of degree $2$ in $e_3$, with the coefficient of $e_3^2$ being $-8(t+1)^3(3t-1)^2\leq0$. Thus, $D$ is concave in $e_3$. Now when $e_1,e_2$ are fixed, the minimal and maximal values of $e_3$ on the cube are attained at points where either $2$ of the numbers $x,y,z$ are equal, or one of them is $\pm1$. By symmetry, we are left with the cases $z=1$ and $x=y$.

(5) Case $z=1$. Here $D=8fg$, with the first factor being
$$f=(3+x+y-xy)(1+t^2)+2t(1-x-y-3xy)$$
which is positive, because the sum of the $2$ brackets is $4(1-xy)$, and their difference is $2(1+x)(1+y)$. In what regards $g$, for $x+y$ fixed this is a polynomial of degree $2$ in $xy$, with leading coefficient $t^2-2t-1<0$, so concave, and we just have to look at the cases $x=y$ and $x=\pm1$. For $x=\pm1$ we obtain the values $(1-t)^2(1+y)(1-2ty+t^2)$ and $(1+t)^4(1-y)$, which are both positive. As for the case $x=y=u$, here the value of $g$ is $(t-u)^2h(u)$, with
$$h(u)=(1+u^2)t^2+2(1-2u-u^2)t+3-u^2$$
which is positive, because its discriminant with respect to $t$ is $8(u-1)(u+1)^3\leq0$.

(6) Case $x=y=u$. Here $D=4(t^2+u^2-2tuz)G(z)$, with the first factor being positive, and with $G$ being a polynomial of degree $2$ in $z$. By continuity we can assume $|u|<1$ and $t<1$. The values at the endpoints are as follows, and are strictly positive:
$$G(\pm1)=2(1\pm u)\left(3+2t+3t^2\mp(1+6t+t^2)u\right)h(\pm u)$$

The discriminant of $G$ is $32(1+t)^2p(u^2)$, with $p$ being a polynomial of degree $3$, whose coefficients depend on $t$. Let us prove that $p$ has exactly one root in $(0,1)$. With $s=\frac{v}{1+v}$ and $v>0$ we have
$$(1+v)^3p(s)=Av(v-H)^2-Ev-F$$
$$A=2(1-t)^4(1+t)^2\ ,\ H=\frac{5t+3}{1-t^2}\ ,\ E=3(3-t)^2(1-t^2)^2\ ,\ F=t^2(9-t^2)^2$$

For $v\geq H$ the quantity $A(v-H)^2-E-F/v$ increases strictly, from a negative value to $\infty$, so we have one root here. For $v<H$ we have $(v-H)^2\leq H(H-v)$, and so our polynomial is at most $-AHv^2+Cv-F$, with $C=AH^2-E=(1-t)^2B$, where
$$B=-3t^4+12t^3+56t^2+24t-9$$

If $C\leq0$ there is no root with $v<H$. If $C>0$ then $t>0$, because $B<0$ on $[t_0,0]$, and then $B\leq68t^2+24t-9$. Together with $(1-t)(5t+3)\leq3(1+t)$, this gives
$$CH\leq3(68t^2+24t-9)<256t^2\leq4F$$
with the middle inequality coming from $52t^2-72t+27>0$. Since $C<AH^2$ we obtain $C^2<4AHF$, and so $-AHv^2+Cv-F<0$, and again there is no root with $v<H$.

Thus $p$ has exactly one root in $(0,1)$, which is simple, and depends continuously on $t$. So, the region of the points $(t,u)$ where the discriminant of $G$ is positive has $2$ connected components, exchanged by $u\to-u$. Now assume that $G$ takes a negative value on $[-1,1]$. Then it has $2$ distinct roots in $(-1,1)$, and by continuity this must happen on the whole component, because the roots cannot collide there, and cannot cross $\pm1$. But at $t=0$ we have $p=s(5s^2+6s-9)$, whose root in $(0,1)$ is $0.869\ldots$, and the minimum of $G$ is at $z=-\frac{u(3-u^2)}{9(1-u^2)}$, which is outside $[-1,1]$ for $u^2>0.86$, contradiction. Thus we have $G\geq0$ on $[-1,1]$, and we are done.
\end{proof}

The algebraic identities in the above proof were checked with exact computations, with the program {\tt border.py}. The result itself was first found numerically, and is checked as well, at random values of $a,b,c$, by the program {\tt phases.py}.

We can now find the states of lowest energy, among the product states. We recall that the observed order has the multipoles along the $4$ diagonals of the cube, on the $4$ sublattices.

\begin{theorem}
Assume $a,b>0$ and $-\frac{1}{2}(a+b+\sqrt{8a(a+b)})<c<\frac{1}{2}(2a+b)$. On any periodic box with even sides, the energy per ion of the product states $\otimes_r\rho_r$ is at least $-(8a+4b)$, with equality for exactly $8$ states, given by
$$<T_\nu>_r=\eta_\nu(-1)^{r_\nu}\sqrt{2/3}\quad,\quad\eta\in\{\pm1\}^3$$
which are all images of a single one, via the translations of the lattice and the time reversal.
\end{theorem}

\begin{proof}
We have $E\geq-\frac{1}{2}(8a+4b)\sum_r|m_r|^2$ by Theorems 3.1 and 3.2, and $|m_r|^2\leq2$ by Theorem 1.3, which gives the estimate. In the equality case $m$ is a combination of the eigenvectors for the lowest eigenvalue, so let us find these eigenvectors. Assume first $2|c|<2a+b$. Here $C=a+b/2$, and the mixed coupling satisfies $|c|<C$. If $s_x=s_y=s_z=0$, then $V(q)$ is diagonal, with eigenvalues $4a\,c_\lambda(c_\mu+c_\nu)-4b\,c_\mu c_\nu$ with $c_\nu=\pm1$, and the lowest value is attained when $c_\mu=c_\nu=-c_\lambda$, which means $q$ being a point $X$, with eigenvector $e_\lambda$. In the other case all the numbers $A_\lambda$ are strictly positive, and so are the numbers $M_\lambda$, and for $c=0$ the matrix is diagonal, and strictly positive. For $c\neq0$, when replacing $C$ by $|c|$ in the off-diagonal part, the quantity to be compared with $1$ becomes $\sum_\lambda s_\lambda^2/(s_\lambda^2+M_\lambda C/|c|)$, which is strictly smaller than $f(M)\leq1$. Thus the matrix is strictly positive, and there is no eigenvector.

In the case which is left, $c<0$ and $2|c|\geq2a+b$, the matrix $V(q)+8a+4b$ is a convex combination, with nonzero coefficients, of the similar matrices for a smaller value of $|c|$, with $2|c|<2a+b$, and for the value of $|c|$ at the border. Both these matrices are positive, so a vector in the kernel of the combination must be in the kernel of the first one, and we have the same eigenvectors as before.

We conclude that $m_r=(\eta_\nu(-1)^{r_\nu})_\nu$, up to a rescaling of each $\eta_\nu\in\mathbb R$. All the vectors $m_r$ having maximal length, these are along the diagonals, by Theorem 1.3, so $\eta_\nu$ is as in the statement, and the states $\rho_r$ are uniquely determined. Finally, the translations by the vectors of the lattice change $2$ signs of $\eta$, and the time reversal changes all $3$ signs, and so the $8$ states are equivalent.
\end{proof}

The above condition is optimal, because outside the closed interval the lowest eigenvalue is smaller than $-(8a+4b)$, and the order of the corresponding type appears at a higher temperature. For $c<0$ this is a wave having $q$ on the diagonals of the faces, with the angle $\theta$ being in general not a rational multiple of $\pi$. Here is the phase diagram, in terms of the ratios $a/(a+b)$ and $c/(a+b)$, with neptunium oxide being placed by using the values from section 5 below. Observe that the $2$ borders meet the vertical axis $a=0$ at $c=\pm b/2$, and that the region of the order at $X$ becomes bigger with $a$:

\begin{center}
\begin{tikzpicture}[xscale=5.5,yscale=1.15]
\fill[magenta!10] (0,.5)--(1,1)--(1,-1.914)--plot[domain=1:0,samples=60] (\x,{-(1+sqrt(8*\x))/2})--cycle;
\fill[blue!10] (0,.5)--(1,1)--(1,1.6)--(0,1.6)--cycle;
\fill[brown!15] plot[domain=0:1,samples=60] (\x,{-(1+sqrt(8*\x))/2})--(1,-2.3)--(0,-2.3)--cycle;
\draw[thick] (0,.5)--(1,1); \draw[thick] plot[domain=0:1,samples=60] (\x,{-(1+sqrt(8*\x))/2});
\draw[->] (0,0)--(1.1,0) node[right] {\small $\frac{a}{a+b}$}; \draw[->] (0,-2.3)--(0,1.9) node[above] {\small $\frac{c}{a+b}$};
\foreach \x in {.5,1} \draw (\x,0)--(\x,-.06) node[below] {\tiny \x}; \foreach \y in {-2,-1,1} \draw (0,\y)--(-.012,\y) node[left] {\tiny \y};
\fill (.211,-.548) circle [x radius=.012,y radius=.057] node[right,xshift=2pt] {\small ${\rm NpO}_2$};
\node[magenta] at (.72,-.75) {\small order at $X$}; \node[blue] at (.4,1.25) {\small order at $L$}; \node[brown] at (.3,-1.95) {\small other orders};
\node[right,magenta] at (1.3,-.5) {\small observed: $4$ sublattices, $4$ diagonals}; \node[right,blue] at (1.3,1.2) {\small $16$ states, of $2$ types};
\node[right,brown] at (1.3,-2) {\small near $(\pi/2,\pi/2,0)$};
\end{tikzpicture}
\end{center}

\section{Mean field and Ising spins}

Let us discuss now the case $T>0$. In mean field we minimize the free energy among the product states $\otimes_r\rho_r$, on a periodic box with even sides, and we have the following result.

\begin{theorem}
Assume that $a,b,c$ are as in Theorem 3.3, and set $kT_0=8a+4b$. For $T\geq T_0$ the mean field equilibrium state is the disordered one, and for $T<T_0$ the equilibrium states are $\rho_r=e^{h_r\cdot T}/Tr(e^{h_r\cdot T})$, with $h_r=\frac{T_0}{T}<T>_r$, and with
$$<T_\nu>_r=\eta_\nu(-1)^{r_\nu}\sqrt{2/3}\,u\quad,\quad\eta\in\{\pm1\}^3$$
with $u>0$ being the solution of the equation $u=\tanh(uT_0/T)$.
\end{theorem}

\begin{proof}
Let $Z(h)=Tr(e^{h\cdot T})$, as in \cite{kif}. With $h=xn$, $|n|=1$, we have by Proposition 1.2:
$$Z(h)=2\cosh\left(x\sqrt{1+\sqrt3\,|w|}\right)+2\cosh\left(x\sqrt{1-\sqrt3\,|w|}\right)$$

Now observe that $y\to\cosh\sqrt y=\sum_ky^k/(2k)!$ is strictly convex for $y\geq0$. Thus $Z(xn)$ increases with $|w|$, and is maximal precisely when $n$ is along a diagonal, where we have
$$Z(h)=2+2\cosh(\sqrt2\,x)=4\cosh^2\left(\frac{x}{\sqrt2}\right)$$

We use now the variational principle. With $\beta=1/kT$ and $\Lambda=8a+4b$, for a density matrix $\rho$ with $<T>=m$, the entropy satisfies $S(\rho)\leq\log Z(h)-h\cdot m$, for any $h$, with equality when $\rho=e^{h\cdot T}/Z(h)$. By taking $h=\beta\Lambda m$, and by using Theorems 3.1 and 3.2 for the energy, the free energy $F$ satisfies
$$F\geq\sum_r\left(-\frac{\Lambda}{2}|m_r|^2+\Lambda|m_r|^2-kT\log Z(\beta\Lambda m_r)\right)\geq\sum_rg(|m_r|)$$
with $g(x)=\Lambda x^2/2-2kT\log(2\cosh(\beta\Lambda x/\sqrt2))$. With $x=\sqrt2\,u$ this function is
$$g=\Lambda u^2-2kT\log(2\cosh(\beta\Lambda u))$$
which is twice the free energy of an Ising spin. Thus the minimum is at $u=\tanh(\beta\Lambda u)$, with $u>0$ when $\beta\Lambda>1$, and $u=0$ otherwise. The states in the statement have this free energy, and the uniqueness follows as in the proof of Theorem 3.3, by using that the maximum of $Z$ over the directions is only attained along the diagonals.
\end{proof}

Together with Theorem 3.3, this proves the main part of Theorem B. Outside the closed interval there, let $\Lambda$ be the opposite of the lowest eigenvalue, which is bigger than $8a+4b$. The same computation shows that the disordered state is the equilibrium one for $kT\geq\Lambda$, and it is not stable for $kT<\Lambda$, so the transition is at $kT=\Lambda$, with the order appearing at the points $q$ found in section 3, which are not the points $X$.

In other words, in the situation of Theorem 4.1, in mean field each neptunium ion behaves as $2$ independent Ising spins $s_1,s_2=\pm1$, in the same field, with the $4$ levels $-2,0,0,2$ being those of $s_1+s_2$. This makes the computations explicit, and we have the following consequences.

\begin{theorem}
In the above ordered states, and with $T_0,u$ being as above:
\begin{enumerate}
\item The levels of the ions are $0,2kT_0u,2kT_0u,4kT_0u$.
\item The quadrupole moments are $<Q_\lambda>_r=-\eta_\mu\eta_\nu(-1)^{r_\mu+r_\nu}u^2/\sqrt3$.
\item The entropy per ion is twice the one of an Ising spin, going from $0$ to $k\log4$, and the specific heat has a jump of $3k$ per ion at $T_0$.
\end{enumerate}
\end{theorem}

\begin{proof}
Here (1) is clear, because the field acting on the ion is $h=\Lambda m$ with $|m|=\sqrt2\,u$, and $n\cdot T$ has eigenvalues $\sqrt2,0,0,-\sqrt2$, which gives $\pm2\Lambda u$ and $0,0$. Regarding (2), for $n$ diagonal we have $n\cdot T=(s_1+s_2)/\sqrt2$, and so $(n\cdot T)^2=1+s_1s_2$. But Proposition 1.2 gives $(n\cdot T)^2=1-\sqrt3\sum_\lambda n_\mu n_\nu Q_\lambda$, and since by symmetry the $3$ terms have equal averages, and $<s_1s_2>=u^2$, we obtain $n_\mu n_\nu<Q_\lambda>=-u^2/3\sqrt3$, as claimed. Finally, (3) follows from the proof of Theorem 4.1, with the jump for an Ising spin being $3k/2$.
\end{proof}

The above formulas were checked with the program {\tt spins.py}. Here is the picture, as function of $T/T_0$. The primary order is in $u$, the quadrupoles are in $u^2$, and the X-ray intensities, which are quadratic in the quadrupoles, are in $u^4$:

\begin{center}
\begin{tikzpicture}[xscale=7,yscale=3]
\draw[->] (0,0)--(1.1,0) node[right] {\small $T/T_0$}; \draw[->] (0,0)--(0,1.12);
\foreach \x in {0.25,0.5,0.75,1} {\draw (\x,0)--(\x,-.03) node[below] {\tiny \x}; \draw (0,\x)--(-.012,\x) node[left] {\tiny \x};}
\foreach \p/\c in {1/magenta,2/blue,4/brown} \draw[thick,\c] (0,1)--(.14,1) plot[domain=7:.01,samples=200] ({tanh(\x)/\x},{pow(tanh(\x),\p)});
\node[magenta] at (.83,.77) {\small $u$}; \node[blue] at (.69,.58) {\small $u^2$}; \node[brown] at (.55,.52) {\small $u^4$};
\end{tikzpicture}
\end{center}

Regarding now the experiments, the volume of the crystal depends on the energy of the bonds, and so, at the first order, on $u^2$. This contraction was measured in \cite{man}, and it was found in \cite{pok} that it reaches about $60\%$ of its final value at $T=\frac{3}{4}T_0$, in agreement with the numerical computations there. In our model this is a one line computation, with $u=0.776$ at this temperature, and $u^2=0.60$.

As a last result here, let us go beyond the border $2c=2a+b$, where the order is at the points $L$. There are $4$ such points, up to the symmetries of the wave vectors, and they correspond to the vectors $v_1=(1,1,1)$, $v_2=(1,-1,-1)$, $v_3=(-1,1,-1)$, $v_4=(-1,-1,1)$, and to the signs $\chi_i(r)=(-1)^{<v_i,r>/2}$.

\begin{theorem}
Assume $a,b>0$ and $2c>2a+b$, and consider a periodic box with sides divisible by $4$. The mean field transition is at $kT_0=8c$, and for $T<T_0$ there are exactly $16$ equilibrium states, given by
$$<T>_r=\sqrt{2/3}\,u\sum_id_i\chi_i(r)v_i$$
with $u$ being as before, and with $d\in\mathbb R^4$ having either one entry $\pm1$ and the other ones $0$, or all the entries $\pm1/2$, with an odd number of minus signs.
\end{theorem}

\begin{proof}
For $2c>2a+b$ the vector $D$ appears with a nonzero coefficient in the proof of Theorem 3.1, so the equality case there requires $s_x^2=s_y^2=s_z^2=1$, which means $q$ being a point $L$. Thus the eigenvectors for the eigenvalue $-8c$ are the combinations of the vectors $\chi_iv_i$, and as in the proof of Theorem 4.1, what we have to find are the numbers $d_i$ such that the $3$ components of $\sum_id_i\chi_i(r)v_i$ are $\pm1$, for any $r$.

We have $\sum_iv_i=0$, and so $\chi_1\chi_2\chi_3\chi_4=1$, and the translations by $(1,1,0),(1,0,1),(0,1,1)$ show that all the $8$ choices of signs satisfying this condition appear. By taking squares, the condition is that we have $\sum_id_i^2=1$, and $d_id_j+d_kd_l=0$ for any $\{i,j,k,l\}=\{1,2,3,4\}$, because $\chi_i\chi_j=\chi_k\chi_l$. If one of the numbers $d_i$ is $0$, then the products of the other ones, taken by $2$, are $0$ too, and we have a single nonzero entry. Otherwise, by multiplying the equations we obtain that all the numbers $d_i^2$ are equal, so $d_i=\pm1/2$, and the product of these numbers is negative.
\end{proof}

In the first type of states all the ions are along the same diagonal of the cube. In the second type we have $4$ waves at the same time, and all the $4$ diagonals appear. Both types were checked with the program {\tt states.py}. As for the other border, for $c$ negative, the situation there is more complicated, and we only know where the order appears.

\section{The true interactions}

In order to see what the couplings $a,b,c$ are, we use the results in \cite{pok}. What is computed there, with no adjustable parameters, is the full table of interactions between $2$ neighboring ions, which is a $15\times15$ matrix, with $38$ distinct nonzero entries, given in the supplement there, with a precision of $0.01$ meV. This table is written in the frame of the bond, and in terms of the tensors of a spin $3/2$, which describes the $4$ states of the ion, in a certain basis.

The program {\tt table.py} writes this table in the cubic frame, by using the action of the symmetries of the cube on the $4$ states, as coming from the wave functions given in \cite{pok}. We have here a good test, because these symmetries must leave invariant the interactions of the bond. For the bond $(-1,0,1)$, this is true up to $0.004$ meV, which is below the precision of the table, when the local axis $z$ is taken along the bond, the local axis $y$ along $(0,1,0)$, and the tensors with $Q=-2$ with the opposite sign, and is false by about $1$ meV for the other choices of axes. So, these are the conventions that we use, and we average the table over the symmetries of the bond.

With our notations, where $T_\nu^2=1$, the couplings of the order parameter are as follows:
\begin{center}
\begin{tabular}{|c|c|c|c|c|}\hline
$a$&$b$&$c$&$2a+b$&$2|c|$\\\hline
$0.137$ meV&$0.511$ meV&$-0.355$ meV&$0.79$ meV&$0.71$ meV\\\hline
\end{tabular}
\end{center}

\medskip
Thus the biggest coupling is the ferromagnetic one, $b$, inside the planes, and not the antiferromagnetic one $a$, considered in \cite{kub}. The condition in Theorem 3.3 is satisfied, with the allowed values of $c$ being between $-0.746$ meV and $0.393$ meV, and neptunium oxide is far from both borders.

The mean field theory for the whole table, with the program {\tt meanfield.py}, gives the following results, to be compared with those in \cite{pok}, and with the experiment:
\begin{center}
\begin{tabular}{|c|c|c|c|}\hline
&from the table&values in \cite{pok}&experiment\\\hline
transition&$36.5$ K&$37$ K&$25.5$ K\\\hline
first level, doublet&$6.3$ meV&$6.1$ meV&$6.4$ meV\\\hline
second level&$12.6$ meV&$12.2$ meV&$11$-$18$ meV\\\hline
\end{tabular}
\end{center}

\medskip
Starting with $40$ random states of a box with $32$ ions, the iteration of the mean field equations, at $0.3$ K, always leads to the observed order, with $-3.14$ meV per ion. The ordered state is also given in the supplement of \cite{pok}, and it coincides with the one in our Theorem 3.3, with the magnetic part being formed by $T$ only, and with the same energy. This absence of the other magnetic multipoles comes in fact from symmetry, as follows.

\begin{proposition}
At the points $X$, the component $T_\lambda$ along the direction of $q$ does not mix with any of the other magnetic multipoles of the ion, for any couplings between neighbors.
\end{proposition}

\begin{proof}
We can take $q=(0,0,\pi)$. This point is preserved by the rotation of order $4$ around $z$, and by the half turns around $x,y$ and around the diagonals of the plane $xy$. Under these operations, the $10$ magnetic multipoles consist of $2$ vectors, the multipole $T$, and the octupole $xyz$. The component $z$ of a vector is invariant under the rotation of order $4$, and $T_z$ changes sign, so these don't mix. The octupole $xyz$ changes sign as well, but under the half turn around $x$ it is invariant, while $T_z$ changes sign, so these don't mix either. Finally, the components $x,y$ change sign under the half turn around $z$, and $T_z$ does not.
\end{proof}

Thus the order at $X$ appears at $kT_0=8a+4b$ for the full table too. In what regards the results in section 4, these are slightly changed by the couplings of the quadrupoles, which appear below $T_0$. In the ordered state, the energy levels of an ion are those of $2$ Ising spins which are no longer independent,
$$H=-kT_0u(s_1+s_2)+gv\,s_1s_2$$
with $u=<s_i>$ and $v=<s_1s_2>$, and the program {\tt channels.py} gives $g=0.015$ meV. Thus the levels at $T=0$ are $2(kT_0-g)=6.26$ meV, instead of $6.29$ meV, and $4kT_0=12.58$ meV. At $T=\frac{3}{4}T_0$ we have $u=0.773$, instead of $0.776$, and $v$ differs from $u^2$ by $0.0006$ only. The jump of the specific heat becomes $3k\,\frac{kT_0+g}{kT_0+4g}=2.96\,k$. So, all these corrections are very small.

There is as well the question whether another order, formed by the other multipoles, could compete with the observed one. With the full table, the next candidates are at the points $L$, as a mixture of $T$ and of the vectors, with a mean field transition at $17.1$ K, and then at $X$, with the vectors, at $15.0$ K. This is less than half of $36.5$ K, so the observed order has no serious competitor, in mean field. We can summarize this section as follows.

\begin{theorem}
For the full table of interactions in \cite{pok}, the part which involves the order parameter $T$ is the model with couplings $a,b,c$, with the above values. This model satisfies the condition in Theorem 3.3, and its mean field equilibrium states are the observed ones.
\end{theorem}

\begin{proof}
The first assertion is Proposition 2.1, with the values of $a,b,c$ being computed with {\tt table.py}. The second assertion is clear from the values, and the last one is Theorem 4.1.
\end{proof}

\section{Waves above the ordered state}

Let us discuss now the fluctuations, first at low temperature. Since the matrices $T_\nu$ do not commute, the ordered state is not an eigenstate of the Hamiltonian, and the question is how far it is from the true ground state. The standard method is that of keeping the terms which are quadratic in the excitations, with the $3$ excited levels of each ion being regarded as $3$ harmonic oscillators.

We will need the following fact, which is of independent interest.

\begin{proposition}
The antiunitary $A=(i\tau_y\otimes i\sigma_y)K$, with $K$ being the complex conjugation, satisfies $A^2=1$, and commutes with $T_x,T_y,T_z$. Thus, in a suitable basis of $\mathbb C^4$, these $3$ matrices are all real.
\end{proposition}

\begin{proof}
The matrix $i\tau_y\otimes i\sigma_y$ is real, with square $1$, and so $A^2=1$. On $\mathbb C^2$ the antiunitary $i\sigma_yK$ changes the signs of all $3$ Pauli matrices, and so $A$ changes the signs of all the matrices $\tau_\mu$ and $\sigma_\nu$, and commutes with their products. Finally, an antiunitary with $A^2=1$ is the complex conjugation, in a suitable basis.
\end{proof}

Here is now our first result, at $c=0$, where by Theorem 2.2 we can use the ferromagnetic picture, with all the ions in the same state. We recall that we have $kT_0=8a+4b$.

\begin{theorem}
At $c=0$, and in the harmonic approximation, the excitations above the ordered state consist of a flat level at $4kT_0$, and of $2$ bands, given by
$$\omega_\pm(q)^2=\Delta^2+\frac{\Delta}{3}\left(v_x+v_y+v_z\pm\sqrt{v_x^2+v_y^2+v_z^2-v_xv_y-v_yv_z-v_zv_x}\right)$$
with $\Delta=2kT_0$ and $v_\lambda=-4a\,c_\lambda(c_\mu+c_\nu)-4b\,c_\mu c_\nu$. The lowest energy is $\sqrt2\,kT_0$, attained at $q=0$.
\end{theorem}

\begin{proof}
Let $|0>$ be the state of the ion with $<T_\nu>=\sqrt{2/3}$ for any $\nu$, and $|3>$ be the eigenvector of $T_x+T_y+T_z$ with the opposite eigenvalue. In mean field the levels are $0,\Delta,\Delta,2\Delta$, as in Theorem 4.2. Let $R$ be the rotation of order $3$ around the diagonal, acting on $\mathbb C^4$. Since $|0>$ is preserved by the half turns around the axes orthogonal to the diagonal, which transform $R$ into $R^{-1}$, its eigenvalue with respect to $R$ is real, and the same holds for $|3>$, and so these eigenvalues are both $-1$, because $R^3=-1$. Thus the numbers $<3|T_\nu|0>$ do not depend on $\nu$, and since their sum is $0$, they vanish. We conclude that we have
$$T_\nu|0>=\sqrt{2/3}\,|0>+t_\nu$$
with $t_\nu$ being in the space of the doublet. By Proposition 6.1 we can take this space to be $\mathbb R^2$. From $T_\nu^2=1$ we obtain $|t_\nu|^2=1/3$, and we have $t_x+t_y+t_z=0$. Thus $t_\nu=e_\nu/\sqrt3$, with $e_x,e_y,e_z$ being unit vectors in the plane, at $120^\circ$.

It follows that the third excited level does not move, which gives the flat level at $2\Delta=4kT_0$, and that the $2$ other ones are $2$ oscillators of frequency $\Delta$, coupled by the quadratic form $W=\frac{1}{3}\sum_\nu v_\nu e_\nu e_\nu^t$, because the numbers $v_\nu$ are the Fourier transforms of the ferromagnetic couplings. Such oscillators have frequencies given by $\omega^2=\Delta^2+2\Delta w$, with $w$ being the eigenvalues of $W$, and these eigenvalues are
$$w=\frac{1}{6}\left(v_x+v_y+v_z\pm\sqrt{v_x^2+v_y^2+v_z^2-v_xv_y-v_yv_z-v_zv_x}\right)$$
which gives the formula in the statement. Finally, we have $v_\nu\geq-kT_0$ and $\sum_\nu e_\nu e_\nu^t=3/2$, so $w\geq-kT_0/2=-\Delta/4$, with equality at $q=0$, and so $\omega^2\geq\Delta^2/2$, as claimed.
\end{proof}

As an illustration, here are the bands along the line from $q=0$ to $(0,0,\pi)$, and then to $(\pi/2,\pi/2,\pi/2)$ and back to $0$, for the couplings $a,b$ of neptunium oxide, with $c=0$:

\begin{center}
\begin{tikzpicture}[xscale=3.2,yscale=.3]
\draw[->] (0,0)--(0,15) node[above] {\small meV}; \draw (0,0)--(3,0);
\foreach \x/\n in {0/{$0$},1/{$X$},2/{$L$},3/{$0$}} {\draw[gray!50] (\x,0)--(\x,14); \node[below] at (\x,0) {\small \n};}
\foreach \y in {4,8,12} \draw (0,\y)--(-.03,\y) node[left] {\tiny \y};
\draw[thick,brown] (0,12.58)--(3,12.58);
\draw[thick,blue] plot coordinates {(0,4.45)(0.0833,4.51)(0.167,4.69)(0.25,4.95)(0.333,5.28)(0.417,5.64)(0.5,6.01)(0.583,6.35)(0.667,6.65)(0.75,6.9)(0.833,7.09)(0.917,7.2)(1,7.24)(1,7.24)(1.08,7.22)(1.17,7.18)(1.25,7.11)(1.33,7.01)(1.42,6.9)(1.5,6.78)(1.58,6.66)(1.67,6.54)(1.75,6.44)(1.83,6.36)(1.92,6.3)(2,6.29)(2,6.29)(2.08,6.26)(2.17,6.18)(2.25,6.05)(2.33,5.88)(2.42,5.67)(2.5,5.44)(2.58,5.2)(2.67,4.97)(2.75,4.76)(2.83,4.59)(2.92,4.48)(3,4.45)};
\draw[thick,magenta] plot coordinates {(0,4.45)(0.0833,4.48)(0.167,4.59)(0.25,4.76)(0.333,4.98)(0.417,5.22)(0.5,5.46)(0.583,5.69)(0.667,5.9)(0.75,6.07)(0.833,6.2)(0.917,6.28)(1,6.31)(1,6.31)(1.08,6.31)(1.17,6.31)(1.25,6.31)(1.33,6.31)(1.42,6.3)(1.5,6.3)(1.58,6.3)(1.67,6.29)(1.75,6.29)(1.83,6.29)(1.92,6.29)(2,6.29)(2,6.29)(2.08,6.26)(2.17,6.18)(2.25,6.05)(2.33,5.88)(2.42,5.67)(2.5,5.44)(2.58,5.2)(2.67,4.97)(2.75,4.76)(2.83,4.59)(2.92,4.48)(3,4.45)};
\node[right,brown] at (3.05,12.58) {\small $4kT_0$}; \node[right,magenta] at (3.05,4.45) {\small $\sqrt2\,kT_0$};
\end{tikzpicture}
\end{center}

With the full table we can do the same computation numerically, with the program {\tt waves.py}, which confirms as well the above formula. The results, which do not change when refining the grid of wave vectors, are as follows:
\begin{center}
\begin{tabular}{|c|c|c|c|}\hline
&lower bands&upper bands&order parameter\\\hline
couplings $a,b$&$4.4$-$7.2$ meV&$12.6$ meV&$-0.4\%$\\\hline
couplings $a,b,c$&$4.4$-$7.3$ meV&$12.6$ meV&$-0.6\%$\\\hline
full table&$4.3$-$7.2$ meV&$11.8$-$14.0$ meV&$-4.4\%$\\\hline
\end{tabular}
\end{center}

\medskip
These numbers agree with the peak at $6.4$ meV, and with the lower part of the broad signal at $11$-$18$ meV. We also see that the reduction of the order parameter by the quantum fluctuations is very small in this approximation, so that the mean field looks reliable at low temperature. This is something that we did not expect, because for a single bond, or for a tetrahedron, the true ground state is very different from the ordered one. For instance, the tetrahedra give the rigorous lower bound of $-5.82$ meV for the energy per ion, to be compared with the value $-3.14$ meV for the ordered state, and $-3.40$ meV in the harmonic approximation.

In the above table, the lowest energy is the same for the couplings $a,b$ and $a,b,c$. This is not a coincidence, and we have in fact the following general result.

\begin{theorem}
For $a,b>0$ and for any $c$ in the closed interval of Theorem B, in the harmonic approximation the lowest energy of the waves above the ordered state is $\sqrt2\,kT_0$, and there is a flat level at $4kT_0$.
\end{theorem}

\begin{proof}
We use the unitaries $U_r$ from Theorem 2.2, and the vectors $t_\nu\in\mathbb R^2$ from the proof of Theorem 6.2. On the ion $r$ the matrix $T_\nu$ corresponds to $s_\nu(r)T_\nu$, and so maps the lowest state to a multiple of itself plus $s_\nu(r)t_\nu$, with no component on the third excited level, and this gives the flat level. For the doublets, the quadratic form is $W=B^tVB$, with $V$ being the matrix of couplings, and with $B$ being the block diagonal matrix having as rows the vectors $s_\nu(r)t_\nu$. We have $B^tB=\sum_\nu t_\nu t_\nu^t=1/2$, and by Theorem 3.1 and Theorem 3.2 we have $V\geq-kT_0$, so we obtain
$$W\geq-kT_0B^tB=-\frac{kT_0}{2}$$

On the other hand, if $\xi\in\mathbb R^2$ is the same for all the ions, the components of $B\xi$ are $s_\nu(r)<t_\nu,\xi>$, and this is a combination of the waves at the $3$ points $X$, which are eigenvectors of $V$, with eigenvalue $-kT_0$. Thus the lowest eigenvalue of $W$ is exactly $-kT_0/2$, and with $\omega^2=\Delta^2+2\Delta w$ and $\Delta=2kT_0$, as before, we obtain $\omega^2=2(kT_0)^2$, as claimed.
\end{proof}

This was checked as well with the program {\tt states.py}, for various values of the couplings. For $c\neq0$ the bands of the $4$ sublattices mix, and there is no simple formula for them.

\section{Fluctuations and the transition}

According to Theorem 4.2, in mean field the first level at low temperature is at $2kT_0$. This relation does not involve the couplings, and we can use it for computing $T_0$ from the neutron data:
$$\frac{6.4\ {\rm meV}}{2k}=37.1\ {\rm K}\quad,\quad\frac{25.5}{37.1}=0.69$$

This is not a precise measurement of $T_0$, because the peak seen in a powder is an average over the waves, with certain weights, and not exactly the level of the ion. Still, the value $37.1$ K agrees with the one coming from the couplings in \cite{pok}, which is $36.5$ K, and both are well above $25.5$ K. So, we would like to understand how much of this difference comes from the fluctuations, which at $T_0$ are no longer small.

The simplest way of taking into account the fluctuations is the spherical approximation, where the conditions $T_\nu^2=1$ are only imposed in average. By using the formulas in section 3, this gives:

\begin{proposition}
In the spherical approximation, and for $a,b,c$ as in Theorem 3.3, the transition is at
$$\frac{1}{kT_s}=\frac{1}{3}\int Tr\left(\frac{1}{V(q)+8a+4b}\right)dq$$
with the integral being normalized, and is convergent. In particular we have $T_s<T_0$.
\end{proposition}

\begin{proof}
In this approximation the correlations at temperature $T$ are given by the matrices $(\beta V(q)+\mu)^{-1}$, with $\mu$ being such that the average over $q$ of the diagonal entries is $1$, these entries being equal, by symmetry. At the transition the lowest eigenvalue vanishes, so $\mu=\beta(8a+4b)$, and this gives the formula. By the proof of Theorem 3.3, the matrix $V(q)+8a+4b$ is degenerate only at the points $X$, along one direction. At distance $p$ from $q=(0,0,\pi)$ the corresponding eigenvalue is $4ap_z^2+2(a+b)(p_x^2+p_y^2)$, up to terms of order $4$, and since we are in dimension $3$, the integral converges. Finally, since $V(q)$ has trace with average $0$, the last assertion follows from the convexity of $x\to1/x$.
\end{proof}

With the program {\tt spherical.py} we obtain the following values, for the ratio $T_s/T_0$, with $a,b$ being those of neptunium oxide, as function of $c$:
\begin{center}
\begin{tabular}{|c|c|c|c|c|c|c|c|}\hline
$2c/(2a+b)$&$-1$&$-0.75$&$-0.5$&$-0.25$&$0$&$0.25$&$0.5$\\\hline
$T_s/T_0$&$0.633$&$0.668$&$0.692$&$0.706$&$0.711$&$0.706$&$0.687$\\\hline
\end{tabular}
\end{center}

\medskip
For neptunium oxide we have $2c/(2a+b)=-0.90$, and the ratio is $0.648$, so the transition is at $23.6$ K, to be compared with the experimental $25.5$ K, and with the mean field $36.5$ K. The same computation with all the $10$ magnetic multipoles, and with the full table, gives $23.5$ K, so the other multipoles do not matter, in this approximation.

The spherical approximation ignores the fact that the matrices $T_\nu$ do not commute, and in order to do better, we use the high temperature series. We denote by $\chi$ the susceptibility for the observed order, that is, the response of $<T_\nu>_r$ to a field of type $(-1)^{r_\nu}$, multiplied by $kT$. In mean field this is $\chi=1/(1-T_0/T)$, and in general we have:

\begin{proposition}
With $\beta=1/kT$, $J=8a+4b$ and $S=8a^2+4b^2+8c^2$, we have
$$\chi=1+J\beta+\left(J^2-\frac{7}{6}\,S\right)\beta^2+O(\beta^3)$$
In the spherical approximation the formula is the same, with $7/6$ replaced by $1$.
\end{proposition}

\begin{proof}
At order $1$ we obtain the sum $J$ of the couplings of an ion with its neighbors, with the signs of the order. At order $2$, the terms with $2$ different bonds come from the paths $r\to r'\to r''$ with $r''\neq r$, and since $Tr(T_\mu T_\nu)=0$ for $\mu\neq\nu$, their sum is $J^2-S$, with $S$ being the sum of the squares of the couplings of $T_\nu$, which corresponds to $r''=r$. What is left are the terms with the same bond, used twice. Let $K$ be the interaction of this bond, multiplied by $-\beta$, and let $tr$ be the normalized trace. The $2$ operators $T_\nu$ must be on the same ion, because the conjugation by $\tau_y\otimes1$ changes the sign of all $3$ matrices, and so $tr(T_\mu T_\nu T_\lambda)=0$, for any $\mu,\nu,\lambda$. We obtain
$$\frac{2\,tr(K^2)+tr(T_\nu KT_\nu K)}{6}-\frac{tr(K^2)}{2}$$

By Proposition 1.2 we have $(T_\mu T_\nu+T_\nu T_\mu)^2=3$ for $\mu\neq\nu$, and so $tr(T_\nu T_\mu T_\nu T_\mu)=1/2$. Thus the average over $\nu$ of the second term in the numerator is $\frac{1}{3}(1+\frac{1}{2}+\frac{1}{2})tr(K^2)=\frac{2}{3}tr(K^2)$, and the above quantity is $-tr(K^2)/18$, in average. By summing over the bonds of the ion, whose numbers $tr(K^2)$ have sum $3S\beta^2$, we obtain $-S\beta^2/6$, as claimed. In the spherical approximation, this follows by expanding the formula in the proof of Proposition 7.1.
\end{proof}

Thus the noncommutation amounts to an increase of the fluctuations, by $1/6$ at this order. At higher orders we have used $2$ programs. The program {\tt series.py} computes the series up to order $5$, as a sum over the connected clusters of bonds, for any table of interactions. The program {\tt graphs.py} goes up to order $7$, for the couplings $a,b,c$, as a sum over the graphs on the lattice which can be drawn in one line, and was tested on the Ising model, where the series is known. Here are the coefficients, with $x=T_0/T$, and with the results of the $2$ programs being the same, up to order $5$:
\begin{center}
\begin{tabular}{|c|c|c|c|c|c|c|c|}\hline
&$x$&$x^2$&$x^3$&$x^4$&$x^5$&$x^6$&$x^7$\\\hline
couplings $a,b$&$1$&$0.8586$&$0.7121$&$0.5745$&$0.4567$&$0.3594$&$0.2808$\\\hline
couplings $a,b,c$&$1$&$0.7393$&$0.5024$&$0.3570$&$0.2553$&$0.1754$&$0.1197$\\\hline
full table&$1$&$0.5816$&$0.1928$&$0.1170$&$0.1642$&&\\\hline
\end{tabular}
\end{center}

\medskip
In order to estimate the transition temperature, we must find where $\chi$ diverges. We assume that the transition is continuous, with $\chi$ having exponent $1.39$, as for the usual magnets with $3$ components, and we use $2$ methods. The first one is that of looking for the poles of the rational approximations of $\chi^{1/1.39}$, and the second one is that of expressing $x$ in terms of $w=x\chi/(1+x\chi)$, which goes to $1$ at the transition, and computing the value there. On the ferromagnet of spin $1/2$ on the same lattice, the first $5$ coefficients lead to values of $T/T_0$ between $0.67$ and $0.70$, to be compared with $0.669$, from long series \cite{oib}. For the couplings $a,b,c$ of neptunium oxide, here is what we obtain, at orders $5,6,7$:

\begin{center}
\begin{tikzpicture}[xscale=2.1,yscale=42]
\draw[->] (4.4,.625)--(7.9,.625) node[right] {\small order}; \draw[->] (4.4,.625)--(4.4,.711) node[above] {\small $T/T_0$};
\foreach \x in {5,6,7} \draw (\x,.625)--(\x,.6235) node[below] {\tiny $\x$}; \foreach \y in {.64,.66,.68,.70} \draw (4.4,\y)--(4.37,\y) node[left] {\tiny $\y$};
\draw[dashed,gray] (4.4,.6478)--(7.7,.6478) node[right,gray!50!black] {\small spherical approximation}; \draw[dashed,brown] (4.4,.699)--(7.7,.699) node[right] {\small experiment, $25.5/36.5$};
\foreach \x/\y in {5/.676,5/.6755,5/.642,5/.661,6/.637,6/.671,6/.646,7/.648,7/.646,7/.653} \fill[magenta] (\x-.07,\y) circle [x radius=.035,y radius=.00175];
\foreach \x/\y in {5/.684,5/.663,5/.653,6/.638,6/.659,6/.656,6/.654,7/.672,7/.657,7/.655} \fill[blue] (\x+.07,\y) circle [x radius=.035,y radius=.00175];
\node[right,magenta] at (7.7,.68) {\small first method}; \node[right,blue] at (7.7,.668) {\small second method};
\end{tikzpicture}
\end{center}

At order $7$ we have values between $0.646$ and $0.672$, which means between $23.6$ K and $24.5$ K, and with the exponent $1.24$ or $1.5$ instead of $1.39$ the values move by about $0.5$ K. So, the model with $3$ couplings has its transition around $24$ K, to be compared with the experimental $25.5$ K, and with no adjustable parameters. This is not a proof, and we do not have a rigorous error bar here. At $c=0$ the values at order $7$ are between $0.742$ and $0.753$, so the coupling $c$ plays an important role in this.

Regarding the full table, the coefficients are much smaller, and too irregular for finding the transition, with the same methods leading to values of $T/T_0$ between $0.51$ and $0.70$. What can be said for sure concerns the coefficient of $x^2$, where we can see the contribution of each multipole, and of the $2$ types of terms in the proof of Proposition 7.2:
\begin{center}
\begin{tabular}{|c|c|c|c|}\hline
&paths&same bond&total\\\hline
$T$ alone&$0.777$&$-0.037$&$0.739$\\\hline
$T$ and the $2$ vectors&$0.770$&$-0.128$&$0.642$\\\hline
all the multipoles except for the $2$ vectors&$0.777$&$-0.044$&$0.733$\\\hline
full table&$0.770$&$-0.188$&$0.582$\\\hline
\end{tabular}
\end{center}

\medskip
These numbers, computed with the program {\tt channels.py}, show that the main effect comes from the $2$ vectors, used twice on the same bond. Their couplings in \cite{pok} are comparable with those of $T$, and they live on the same $4$ states as $T$, so that their fluctuations are at the expense of those of $T$. The spherical approximation does not see this competition, because there each multipole has its own constraint. So, the other multipoles do matter near the transition, and the question of computing the transition temperature with the full table remains open.

Let us also mention that in the spherical approximation the coupling $b$ alone would not give any order. Indeed, at $a=c=0$ the planes are decoupled, for each of the $3$ components, and the integral in Proposition 7.1 diverges. In practice, this only matters for very small values of $a$, with the ratio being still $0.59$ at $2a/(2a+b)=0.1$, and $c=0$.

On the mathematical side now, the main question is as follows.

\begin{question}
Can one prove that our model has long range order at low temperatures, at least for $c=0$, where it is a ferromagnet?
\end{question}

The methods which are available here are the reflection positivity, going back to \cite{dls}, and the contour arguments, used in \cite{bcn} for some related models, having the same type of couplings, with the components of the spins being related to the directions in space. In what regards the reflection positivity, for a quantum ferromagnet one needs the matrices involved to be all real, in a certain basis, and this holds in our case, by Proposition 6.1, in contrast with what happens for the usual Heisenberg ferromagnet. What is missing is the lattice: one needs reflections which cut the bonds, without touching the ions, and the face-centered cubic lattice has none.

There is as well a question regarding the nature of the transition, which is mentioned as being of first order in \cite{frs}, and is continuous in the mean field computations in \cite{pok}, and in Theorem 4.1. Beyond mean field, neither the order of the transition nor its exponents follow from the number of components, and a precise measurement of the latent heat would be very useful here.

\section{Spectrum of the neptunium nuclei}

The nucleus of neptunium-237 has spin $5/2$, and an excited level at $59.5$ keV, of spin $5/2$ too, with the transition being electric dipole. The quadrupole moments of the $2$ levels are equal, up to $1\%$ \cite{sto}. In the cubic phase the electric field gradient vanishes, and there is a single line. In the ordered phase the gradient is nonzero, because of the electric quadrupoles of the ions. Since the nuclei have a small effect on the electrons, we can regard the gradient as being fixed, and given by the computations from the previous sections. We have the following result, regarding the absorption lines.

\begin{theorem}
Assume that the nucleus only sees the electric field gradient, that the quadrupole moments of the $2$ levels are equal, and that the sublevels of the ground state are equally populated. In the ordered phase the gradient is axial, along the diagonal of the ion, and the same for all the ions, up to rotations. With unpolarized isotropic radiation, the spectrum consists of $5$ lines, at the positions $0,\pm6A,\pm12A$, with $A=e^2qQ/40$, and strengths
$$\frac{53}{105}\quad,\quad\frac{16}{105}\ ,\ \frac{16}{105}\quad,\quad\frac{2}{21}\ ,\ \frac{2}{21}$$
which are independent of the temperature, with the splitting $A$ being proportional to $u^2$, in mean field.
\end{theorem}

\begin{proof}
The ordered state is invariant under the rotation of order $3$ around the diagonal of the ion, so the gradient is axial. The levels of spin $I=5/2$ are then $A(3m^2-I(I+1))$, with $A=e^2qQ/4I(2I-1)$, both for the ground state and for the excited state, and so the transition $m\to m'$ is at $3A(m'^2-m^2)$. Since $m'-m\in\{0,\pm1\}$, this gives the $5$ positions. The strengths, normalized such that their sum over all the transitions is $6$, are as follows, by the usual formulas for the vector operators:
$$m\to m:\ \frac{m^2}{I(I+1)}\quad,\quad m\leftrightarrow m+1:\ \frac{I(I+1)-m(m+1)}{2I(I+1)}$$

The transitions $m\to m$ contribute $2$ to the central line, and so do the transitions $-1/2\leftrightarrow1/2$, with $2\cdot\frac{9}{17.5}$, so we obtain $\frac{106}{35}$ in total, which gives $\frac{53}{105}$, after dividing by $6$. The transitions between $\pm1/2$ and $\pm3/2$ give $\frac{16}{105}$ for each of the $2$ lines, and the transitions between $\pm3/2$ and $\pm5/2$ give $\frac{2}{21}$. Finally, the gradient is proportional to the quadrupole moment of the ion, and we can use here Theorem 4.2 (2).
\end{proof}

Here is the picture, with the position of the single line above $T_0$ being at the center:

\begin{center}
\begin{tikzpicture}[xscale=.42,yscale=3.6]
\draw[->] (-15,0)--(15.5,0) node[right] {\small energy};
\foreach \x/\s in {-12/.0952,-6/.1524,6/.1524,12/.0952} \draw[line width=3pt,blue] (\x,0)--(\x,\s);
\draw[line width=3pt,magenta] (0,0)--(0,.5048);
\foreach \x/\n in {-12/{$-12A$},-6/{$-6A$},0/{$0$},6/{$6A$},12/{$12A$}} \node[below] at (\x,0) {\tiny \n};
\node[above,magenta] at (0,.5048) {\small $53/105$}; \foreach \x in {-6,6} \node[above,blue] at (\x,.1524) {\small $16/105$}; \foreach \x in {-12,12} \node[above,blue] at (\x,.0952) {\small $2/21$};
\end{tikzpicture}
\end{center}

The assumption on the populations is satisfied above a few mK, because the sublevels of the ground state are spread over $18A$, which is at most $8$ mK, for the values of $A$ found below. What is left is to estimate $A$. The electric field gradient at the nucleus comes mainly from the $3$ electrons $5f$ of the ion itself, and with the axis being along the diagonal, we have
$$e^2qQ=-(1-R)\,\frac{e^2Q}{4\pi\varepsilon_0}\left<\frac{1}{r^3}\right>\left<\sum_i(3\cos^2\theta_i-1)\right>$$
with $R$ being the shielding coming from the closed shells, discussed in \cite{dks}, and that we keep here as a parameter. The quantities which are needed are as follows:
\begin{enumerate}
\item The nuclear quadrupole moment is $Q=3.886(6)$ barn, from the muonic atoms \cite{laa}.
\item For the average of $1/r^3$ we have done a relativistic Hartree-Fock computation, with the program {\tt radial.py}, which gives $7.24$ and $6.66$ atomic units for the shells with $j=5/2$ and $j=7/2$ of the ion ${\rm Np}^{4+}$, and $6.91$ in average.
\item The sum over the electrons is $-0.057$ in the ordered state, computed with the wave functions in \cite{pok}, with the program {\tt gradient.py}, by assuming that the electrons have $L=6$ and $S=3/2$. With the component $J=9/2$ alone it is $-0.046$.
\end{enumerate}

By putting everything together, we are led to the following conclusion, which is a model estimate.

\begin{theorem}
With the ordered state and the constants above, and by neglecting the other ions, the splitting of the neptunium nuclei at low temperature is given by
$$A=0.19\,(1-R)\ {\rm mm/s}\quad,\quad e^2qQ=7.4\,(1-R)\ {\rm mm/s}$$
with $1$ mm/s being $2.0\cdot10^{-7}$ eV. Thus the lines are at distance $1.1\,(1-R)$ mm/s from each other.
\end{theorem}

\begin{proof}
We have $\frac{e^2}{4\pi\varepsilon_0}\cdot1\,{\rm barn}=9.72\cdot10^{-7}$ eV, per atomic unit of $1/r^3$, and by multiplying by $3.886$, $6.91$ and $0.057$ we obtain $e^2qQ=1.5\cdot10^{-6}$ eV, for $R=0$. On the other hand, $1$ mm/s corresponds to $59.5$ keV divided by the speed of light in mm/s, which is $2.0\cdot10^{-7}$ eV, and this gives the result.
\end{proof}

The lines which are observed for this nucleus in other compounds have a width of about $2.9$ mm/s, see for instance \cite{col}. So, the $5$ lines are not resolved, and what we should see is a single line, staying symmetric, and becoming broader below $T_0$. This is what was observed in \cite{dun}, and interpreted there as coming from a small magnetic moment, before the multipoles were found, and the electric field gradient was proposed as an explanation in \cite{cac}, \cite{pai}. By summing the $5$ lines, the width goes from $2.9$ mm/s to $4.4$ mm/s for $R=0$, and to $4.0$ mm/s for $R=0.2$, as follows:
\begin{center}
\begin{tikzpicture}[xscale=.55,yscale=3.2]
\draw[->] (-10,0)--(10.5,0) node[right] {\small mm/s}; \foreach \x in {-8,-4,0,4,8} \draw (\x,0)--(\x,-.03) node[below] {\tiny $\x$};
\draw[thick,brown,domain=-10:10,samples=161] plot (\x,{1/(1+pow(\x/1.45,2))});
\draw[thick,magenta,domain=-10:10,samples=161] plot (\x,{.5048/(1+pow(\x/1.45,2))+.1524/(1+pow((\x-1.115)/1.45,2))+.1524/(1+pow((\x+1.115)/1.45,2))+.0952/(1+pow((\x-2.23)/1.45,2))+.0952/(1+pow((\x+2.23)/1.45,2))});
\foreach \x/\s in {0/.5048,1.115/.1524,-1.115/.1524,2.23/.0952,-2.23/.0952} \draw[line width=2pt,blue] (\x,0)--(\x,\s);
\node[brown,right] at (1.6,.85) {\small above $T_0$}; \node[magenta,right] at (2.3,.45) {\small low temperature, $R=0$};
\end{tikzpicture}
\end{center}

When comparing with the experiments, some care is needed, because the crystals of neptunium oxide are damaged by their own radioactivity. It was found in \cite{mas} that the line is broad and asymmetric below $25$ K for old samples, and symmetric after annealing.

There are $2$ tests for this interpretation. The first one is the temperature dependence. The $5$ lines have mean square position $\sigma^2=\frac{192}{5}A^2$, and when the splitting is small with respect to the width $\Gamma$, the total width is $\Gamma+6\sigma^2/\Gamma$. Since $A$ is proportional to $u^2$, the broadening near the transition must be in $u^4$. The second test is the direct observation of the splitting, by nuclear quadrupole resonance. For the ground state of the nucleus, the $2$ resonances are at $6A$ and $12A$, and with the above value of $A$, this means
$$\nu_1=54\,(1-R)\ {\rm MHz}\quad,\quad\nu_2=107\,(1-R)\ {\rm MHz}$$
with no magnetic field being needed. By taking only the component $J=9/2$ of the ion, we obtain $44$ and $87$ instead of $54$ and $107$, and this gives an idea of the precision of these numbers. What does not depend on the details is the ratio of the $2$ frequencies, which is $2$, by the symmetry of order $3$, as long as the nucleus only sees the electric field gradient. As far as we know, such resonances were not observed so far for neptunium-237 in this oxide, the only available information being indirect, via oxygen-17.

\begin{question}
Can one observe the $2$ nuclear quadrupole resonances of neptunium-237 in the ordered phase of neptunium oxide, at low temperatures, where the excited electronic levels are empty?
\end{question}

To summarize, the simple model with $3$ couplings explains most of what is known about the ordered phase of neptunium oxide, with simple formulas, namely the directions, the absence of magnetic moments, the structure of the levels, and the temperature dependence of the volume. Its transition is around $24$ K, by taking into account the fluctuations, to be compared with $25.5$ K. What remains to be understood is the role of the other multipoles, which at low temperature is small, but which near the transition is not.

\phantomsection\end{document}